\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cH}{\mathcal{H}}

\usepackage{tikz}
\title[Plurisubharmonic extension from slices]{Plurisubharmonic extension across pluripolar sets from a nonpluripolar family of slices}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 28, 2026}
\begin{document}
\begin{abstract}
A plurisubharmonic function that is locally bounded above near a closed pluripolar
set $E$ extends across $E$.
We study when a bound on some of the slices is enough.
Let $E$ be a closed pluripolar subset of the polydisc $\Delta^m\times\Delta$, contained in
$\{\lvert w\rvert<r\}$ for some $r<1$, and let $u(z,w)$ be plurisubharmonic on the
complement of $E$.
We prove that $u$ extends to $\Delta^m\times\Delta$ if $u(z,\cdot)$ is locally bounded
above near $E$ for every $z$ in a set $A\subset\Delta^m$ that is not pluripolar.
This was conjectured by Chen, Wu and Wang, and it was known for complete pluripolar $E$.
The condition on $A$ is known to be sharp.
The proof propagates the vanishing of negative Laurent coefficients of weighted $L^2$
holomorphic functions from $A$ to all of $\Delta^m$.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:introduction}

A plurisubharmonic function on the complement of a closed pluripolar set extends across the set if it is locally bounded above near the set \cite[Chapter~I, Theorem~5.24]{Dem}.
How much of this bound is needed?
For a hyperplane, Siu \cite[Proposition~13.4]{Si74} proved that a bound near a single point is enough.
Harvey and Polking \cite{HP75} showed that even bounds on one-dimensional slices suffice.
Let $\Delta$ be the unit disc, and let $u(z,w)$ be a plurisubharmonic function on $\{w\ne0\}$ in the polydisc $\Delta^m\times\Delta$.
Then $u$ extends if $u(z,\cdot)$ is bounded above near $w=0$ for every $z$ in a set that is not pluripolar.

Chen, Wu and Wang \cite[Conjecture~4.1]{CWW} conjectured that the hyperplane $\{w=0\}$ can be replaced by any closed pluripolar set $E$ that is contained in $\{\lvert w\rvert<r\}$ for some $r<1$.
This was known for \emph{complete pluripolar} sets, that is, for sets that are locally of the form $\{q=-\infty\}$ with a plurisubharmonic function $q\not\equiv-\infty$ \cite[Proposition~4]{EA92}.
A general pluripolar set is only contained in a complete pluripolar set.
We prove the conjecture.

\subsection{Results}\label{subsec:results}

Throughout, $m\ge1$ is an integer, $\Delta_r=\{w\in\C:\lvert w\rvert<r\}$ for $r>0$, $\Delta=\Delta_1$, and
\[
\Omega=\Delta^m\times\Delta\subset\C^{m+1}
\]
with coordinates $(z,w)$, $z\in\Delta^m$, $w\in\Delta$.
We call $z$ the \emph{parameter}.
For a set $X\subset\Omega$ and $z\in\Delta^m$, the \emph{slice} of $X$ over $z$ is $X_z=\{w\in\Delta:(z,w)\in X\}$.
A function $u$ on the complement of a relatively closed set $E$ is \emph{locally bounded above near} a point $x\in E$ if $u$ is bounded above on $W\setminus E$ for a neighborhood $W$ of $x$.

\begin{theorem}\label{thm:main}
Let $E\subset\Omega$ be a relatively closed pluripolar set with $E\subset\Delta^m\times\Delta_r$ for some $0<r<1$, and let $u$ be a plurisubharmonic function on $\Omega\setminus E$.
Suppose that there is a set $A\subset\Delta^m$ that is not pluripolar such that, for every $z\in A$, the function $u(z,\cdot)$ on $\Delta\setminus E_z$ is locally bounded above near every point of $E_z$.
Then $u$ extends to a plurisubharmonic function on $\Omega$.
\end{theorem}

The bound for $u(z,\cdot)$ may depend on $z$ in an arbitrary way, and $A$ may have measure zero.

The idea of the proof is to test $u$ with holomorphic functions.
By a result of Chen and Yang, we may assume that $\Omega\setminus E$ is pseudoconvex.
On each slice, we consider the holomorphic functions that are in $L^2$ with the weight $e^{-\max(u,0)}$, and the norm of the functional that takes a fixed negative Laurent coefficient in $w$.
The bound on $u(z,\cdot)$ forces this norm to be zero for all $z\in A$ outside a pluripolar set.
By a theorem of Berndtsson \cite[Theorem~2.3]{Be18}, the logarithm of the norm is plurisubharmonic in $z$, or identically $-\infty$.
Since $A$ is not pluripolar, the norm is zero for every $z$.
Hence the $L^2$ holomorphic functions extend across $E$, and this bounds $u$ from above.

\Cref{thm:main} leaves only two possibilities for the set of parameters.

\begin{corollary}\label{cor:dichotomy}
Let $E\subset\Omega$ be a relatively closed pluripolar set with $E\subset\Delta^m\times\Delta_r$ for some $0<r<1$, and let $u$ be a plurisubharmonic function on $\Omega\setminus E$.
Then the set of all $z\in\Delta^m$ such that $u(z,\cdot)$ is locally bounded above near every point of $E_z$ is either pluripolar or equal to $\Delta^m$.
It is equal to $\Delta^m$ if and only if $u$ extends to a plurisubharmonic function on $\Omega$.
\end{corollary}

The condition on $A$ cannot be weakened.
If $\psi\not\equiv-\infty$ is a plurisubharmonic function on $\Delta^m$, then $e^{\psi(z)}/\lvert w\rvert$ is plurisubharmonic on $\{w\ne0\}$ and does not extend, although it vanishes on the slices over $\{\psi=-\infty\}$.
This example is due to El Mir and Jerbi Amamou \cite[p.~780]{EA92}.

For complete pluripolar sets $E$, \cref{thm:main} is contained in \cite[Proposition~4]{EA92}.
To our knowledge, it is new for sets $E$ that are not complete pluripolar.

\subsection{Relation to earlier work}\label{subsec:earlier}

\Cref{tab:hypotheses} compares \cref{thm:main} with the earlier theorems for functions that are bounded above on slices.

\begin{table}[ht]
\centering
\caption{Extension of plurisubharmonic functions that are bounded above near $E$ on the slices over $A$.}
\label{tab:hypotheses}
\begin{tabular}{lll}
\toprule
Result & Closed set $E$ & Set $A$ of parameters\\
\midrule
Harvey and Polking \cite{HP75} & hyperplane $\{w=0\}$ & not pluripolar\\
El Mir and Jerbi Amamou \cite{EA92} & complete pluripolar & not pluripolar\\
Chen, Wu and Wang \cite{CWW} & complete pluripolar & positive measure\\
\cref{thm:main} & pluripolar & not pluripolar\\
\bottomrule
\end{tabular}
\end{table}

\emph{Bounds on slices.}
Siu's theorem holds for hypersurfaces in complex manifolds, if there is a bound near a point of each irreducible component.
The theorem of Harvey and Polking is described in \cite[p.~1 of the arXiv version]{CWW}, and their proof is more elementary than Siu's.
El Mir and Jerbi Amamou \cite[p.~780]{EA92} attribute their proposition to an earlier work of El Mir, and they derive it from extension theorems for closed positive currents.
Toujani and Ben Messaoud \cite[Th\'eor\`eme~4.1]{TB04} give another derivation.
Chen, Wu and Wang \cite[Theorem~1.2]{CWW} gave a proof with $L^2$ methods for sets of parameters of positive measure.
They extend a single holomorphic function, whose restriction to the slice over $z$ is under control only for almost every $z$.
The norms of functionals, which are defined for every $z$, allow us to treat sets of measure zero.

\emph{Complete pluripolar sets.}
The proposition of El Mir and Jerbi Amamou does not apply directly to a set $E$ that is not complete pluripolar.
By a result of Chen and Yang \cite[Section~7.1]{CY}, which we prove in \cref{prop:local-boundedness}, it is enough to consider sets $E$ for which $\Omega\setminus E$ is pseudoconvex.
If all these sets were complete pluripolar, then \cref{thm:main} would follow from it.
For $m=1$, this is essentially a question of Baribeau and Ransford on analytic multifunctions \cite[Problem~D]{BR18}, which is open to our knowledge.
Our proof does not use complete pluripolarity.

\emph{Currents.}
For closed positive currents on the complement of a complete pluripolar set, extension theorems with a condition on the slices over a set that is not pluripolar are due to El Mir and Jerbi Amamou \cite[Th\'eor\`eme~1]{EA92} and to Ben Messaoud and El Mir \cite[Th\'eor\`eme~1]{BE93}.

\emph{Extension without bounds.}
For some sets $E$, every plurisubharmonic function extends.
Cegrell \cite[Theorem~6.5]{Ce78} proved this for compact pluripolar subsets of pseudoconvex open sets in $\C^k$, $k\ge2$.
Xieping Wang \cite[Theorem~1.2]{XW23} proved it for compact complete pluripolar subsets of domains in Stein manifolds of dimension at least two.
Chen and Yang \cite[Theorem~3.8]{CY} proved that every plurisubharmonic function on the complement of a closed pluripolar subset of a bounded pseudoconvex domain extends to the envelope of holomorphy of the complement.
In the setting of \cref{thm:main}, this envelope can be smaller than $\Omega$, for instance if $E$ is the hyperplane $\{w=0\}$.
It is equal to $\Omega$ if the set of all $z$ with $E_z=\varnothing$ is not pluripolar, because the negative Laurent coefficients of a holomorphic function on $\Omega\setminus E$ vanish on this set.
In this case, the condition on $u$ in \cref{thm:main} is empty.

\emph{Variation of Bergman spaces.}
Berndtsson \cite{Be06} proved that the logarithm of the Bergman kernel of the slices of a pseudoconvex domain is plurisubharmonic.
The same holds for the norms of functionals given by a holomorphic family of measures \cite[Theorem~2.3]{Be18}, and Laurent coefficients are of this kind.
We apply this property to the conjecture of Chen, Wu and Wang.

\subsection{Outline}\label{subsec:outline}

\Cref{sec:preliminaries} contains the facts on pluripolar sets and on $L^2$ extension, and the result of Chen and Yang.
In \cref{sec:functionals}, we define the functionals and show that their norms vary plurisubharmonically.
\Cref{sec:proof} contains the proof of \cref{thm:main}, and \cref{sec:sharpness} the proof of \cref{cor:dichotomy} and remarks on the hypotheses.

\subsection{Notation}\label{subsec:notation}

We write $dA$ for the Lebesgue measure on $\C$ and $dV$ for the Lebesgue measure on $\C^k$, $k\ge1$.
Plurisubharmonic functions take values in $[-\infty,\infty)$.
They are not identically $-\infty$ on any connected component of the set on which they are defined, unless we say otherwise.
The definition of pluripolar sets that we use in the proofs is given in \cref{subsec:pluripolar}.

\subsection{AI disclosure}\label{subsec:ai}
The proof of the main theorem was found with GPT-6.3 Astra.
The text, the comparison with the literature and checks of the arguments were produced with Claude Fable~5.2 and Claude Opus~5.6.
\section{Preliminaries}\label{sec:preliminaries}

We collect the known facts that the proof uses, and we prove that the set of points near which a plurisubharmonic function is bounded above is pseudoconvex.
A pseudoconvex open set is not assumed to be connected, and a domain is a connected open set.

\subsection{Pluripolar sets}\label{subsec:pluripolar}

A subset $E$ of an open set $D\subset\C^k$ is \emph{pluripolar} in $D$ if there is a plurisubharmonic function $q$ on $D$, not identically $-\infty$ on any connected component of $D$, such that $E\subset\{q=-\infty\}$.
For $k=1$, such sets are called \emph{polar}.
Often, as in \cite[Section~2]{CWW}, such a function $q$ is required only in a neighborhood of each point of $E$.
The two definitions are equivalent by Josefson's theorem \cite{Jo78}.
Pluripolar sets have Lebesgue measure zero, and the union of two pluripolar subsets of a domain is pluripolar, because the sum of the two functions $q$ is not identically $-\infty$.

\begin{lemma}[{\cite[Chapter~I, Theorem~5.24 and Corollary~5.26]{Dem}}]\label{fact:removable}
Let $D\subset\C^k$ be an open set and $E\subset D$ a relatively closed pluripolar set.
\begin{enumerate}
\item\label{it:removable-psh} Every plurisubharmonic function on $D\setminus E$ that is locally bounded above near every point of $E$ extends to a unique plurisubharmonic function on $D$.
\item\label{it:removable-connected} If $D$ is connected, then $D\setminus E$ is connected.
\end{enumerate}
\end{lemma}

\begin{lemma}[{\cite[Theorem~2.1]{CWW}}]\label{fact:polar-l2}
Let $O\subset\C$ be an open disc and $E\subset O$ a relatively closed polar set.
Then every $L^2$ holomorphic function on $O\setminus E$ extends to a holomorphic function on $O$.
\end{lemma}

\subsection{Extension with the optimal constant}\label{subsec:extension}

We use the extension theorem of Ohsawa and Takegoshi with the constant found by B\l ocki \cite{Bl13}.
We state it for weights $\varphi\ge0$, which is the case that we need.

\begin{lemma}[B\l ocki {\cite[Theorem~1]{Bl13}}]\label{fact:blocki}
Let $R>0$, let $k\ge1$, and let $D\subset\C^{k-1}\times\Delta_R$ be a pseudoconvex open set.
Let $\varphi\ge0$ be a plurisubharmonic function on $D$.
Put $D'=\{x\in\C^{k-1}:(x,0)\in D\}$.
Let $f$ be a holomorphic function on $D'$ with $\int_{D'}\lvert f\rvert^2e^{-\varphi(\cdot,0)}\,dV<\infty$.
Then there is a holomorphic function $F$ on $D$ with $F(\cdot,0)=f$ and
\[
\int_D\lvert F\rvert^2e^{-\varphi}\,dV\le\pi R^2\int_{D'}\lvert f\rvert^2e^{-\varphi(\cdot,0)}\,dV .
\]
For $k=1$, we assume $0\in D$, the function $f$ is a number, and the integral on the right is $\lvert f\rvert^2e^{-\varphi(0)}$.
\end{lemma}

\begin{proof}
For $k\ge2$ and connected $D$, this is the case of the disc in B\l ocki's theorem.
If $D$ is not connected, we apply the theorem to each connected component that meets $\C^{k-1}\times\{0\}$, and we put $F=0$ on the other components.

Let $k=1$.
We apply the case $k=2$ to the set $\Delta\times D$, the weight $(x,t)\mapsto\varphi(t)$ and the constant function $f$ on $\Delta$.
This gives a holomorphic function $H$ on $\Delta\times D$ with $H(\cdot,0)=f$, and we put $F=H(0,\cdot)$.
By the submean inequality for $\lvert H(\cdot,t)\rvert^2$,
\[
\int_D\lvert F\rvert^2e^{-\varphi}\,dA\le\frac1\pi\int_{\Delta\times D}\lvert H(x,t)\rvert^2e^{-\varphi(t)}\,dV(x,t)\le\pi R^2\lvert f\rvert^2e^{-\varphi(0)} .\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:point}
Let $D\subset\Delta^k$ be a pseudoconvex open set, let $\varphi\ge0$ be a plurisubharmonic function on $D$, and let $a\in D$.
Then there is a holomorphic function $F$ on $D$ with $F(a)=1$ and
\[
\int_D\lvert F\rvert^2e^{-\varphi}\,dV\le(4\pi)^ke^{-\varphi(a)} .
\]
\end{corollary}

\begin{proof}
For $0\le l\le k$, let $D_l\subset\C^l$ be the set of all $x$ with $(x,a_{l+1},\dots,a_k)\in D$.
These sets are pseudoconvex, and $D_l\subset\C^{l-1}\times(a_l+\Delta_2)$ for $l\ge1$.
Starting with the value $1$ at the point $a$, we apply \cref{fact:blocki} with $R=2$ successively to $D_1,\dots,D_k$, each time after the translation by $a_l$ in the last variable.
Each step multiplies the bound by $4\pi$.
\end{proof}

\subsection{The set of local boundedness}\label{subsec:local-boundedness}

Let $u$ be a plurisubharmonic function on the complement of a closed pluripolar set $E$.
\Cref{prop:local-boundedness} describes the set of points near which $u$ is bounded above.
It is due to Chen and Yang, who prove it in the proof of \cite[Theorem~3.8]{CY}.
They first prove an estimate in two variables, by applying the maximum principle on level sets of holomorphic functions that avoid $E$.
They then pass to several variables by an induction over Hartogs figures.
We keep their estimate and replace the induction by a single family of discs.
Our proof is complete, so the results of this paper do not depend on their preprint.

\begin{proposition}\label{prop:local-boundedness}
Let $D\subset\C^k$, $k\ge2$, be a bounded pseudoconvex domain, let $E\subset D$ be a relatively closed pluripolar set, and let $u$ be a plurisubharmonic function on $D\setminus E$.
Let $U$ be the set of all points of $D$ that have a neighborhood $W\subset D$ with $\sup_{W\setminus E}u<\infty$.
Then $U$ is a pseudoconvex domain that contains $D\setminus E$.
\end{proposition}

\Cref{lem:two-variables} is a variant of \cite[Section~7.1, Lemmas~B and~C]{CY}, and we follow the proof given there.
We write $(\tau,\sigma)$ for the coordinates of $\C^2$.

\begin{lemma}\label{lem:two-variables}
Let $0<\varepsilon<1<R$, and put
\[
V=\{\lvert\tau\rvert<R,\ \tfrac\varepsilon3<\lvert\sigma\rvert<R\},\qquad
Q=\{\lvert\tau\rvert<1,\ \tfrac\varepsilon2<\lvert\sigma\rvert<1\}.
\]
Let $E\subset V$ be a relatively closed pluripolar set, let $u$ be a plurisubharmonic function on $V\setminus E$, possibly identically $-\infty$, and let $M\in\R$.
Suppose that $u\le M$ at all points of $Q\setminus E$ with $\lvert\tau\rvert\ge1-\varepsilon$ or $\lvert\sigma\rvert\le\varepsilon$.
Then $u\le M$ almost everywhere on $Q$.
\end{lemma}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[gray!22] (0,0) rectangle (5,0.8);
\fill[gray!22] (4.2,0) rectangle (5,3.6);
\draw (0,0) rectangle (5,3.6);
\draw[line width=1.6pt] (0,3.6)--(5,3.6);
\draw[->] (0,-0.35)--(6,-0.35) node[right] {$\lvert\tau\rvert$};
\draw[->] (-0.35,0)--(-0.35,4.3) node[above] {$\lvert\sigma\rvert$};
\node[below] at (5,-0.35) {$1$};
\node[below] at (4.2,-0.35) {$1-\varepsilon$};
\node[left] at (-0.35,3.6) {$1$};
\node[left] at (-0.35,0.8) {$\varepsilon$};
\node[left] at (-0.35,0) {$\varepsilon/2$};
\node[above] at (2.5,3.6) {$B$: no bound for $u$};
\node at (2.5,0.4) {$u\le M$};
\node[rotate=90] at (4.6,2) {$u\le M$};
\draw[dashed] plot[smooth] coordinates {(0.0,1.9) (1.4,2.5) (3.0,2.1) (4.2,1.5) (5,1.3)};
\node at (3.4,2.35) {$Y$};
\fill (1.4,2.5) circle (1.5pt) node[above] {$a$};
\draw[line width=1.1pt] plot[smooth] coordinates {(0.5,3.2) (1.6,3.35) (2.9,3.0) (3.8,3.25)};
\node at (3.2,3.3) {$E$};
\end{tikzpicture}
\caption{The set $Q$ in the coordinates $\lvert\tau\rvert$, $\lvert\sigma\rvert$ (schematic).
A bound for $u$ is known in the shaded region outside $E$.
The curve $Y$ through $a$ avoids $E$ and the side $B$.}
\label{fig:two-variables}
\end{figure}

\begin{proof}
The set $Q$ has three boundary pieces, and we have no bound for $u$ near the piece $B=\{\lvert\tau\rvert\le1,\ \lvert\sigma\rvert=1\}$.
We show that almost every point of $Q$ lies on an analytic curve in $V$ that avoids $B$ and $E\cap\overline Q$ (\cref{fig:two-variables}).
The maximum principle on this curve then gives the bound.

\emph{The hull.}
The set $K=(E\cap\overline Q)\cup B$ is compact.
Let $q\not\equiv-\infty$ be a plurisubharmonic function on $V$ with $E\subset\{q=-\infty\}$.
We subtract a constant and assume that $q<0$ on $B$.
Let $J$ be the set of all $a\in V$ with $\lvert f(a)\rvert\le\max_K\lvert f\rvert$ for every holomorphic function $f$ on $V$.
The open set $V$ is pseudoconvex, so $J$ is also the hull of $K$ with respect to the plurisubharmonic functions on $V$ (\cite[Corollary~2.5.3]{Fo17}, \cite[Section~7.1, Lemma~A]{CY}).
For $\theta>0$, the function $-\log\lvert\sigma\rvert+\theta q$ is plurisubharmonic on $V$.
It is negative on $B$ and equal to $-\infty$ on $E\cap\overline Q$.
Hence $-\log\lvert\sigma(a)\rvert+\theta q(a)\le0$ for all $a\in J$.
If $a\in J\cap Q$ and $q(a)>-\infty$, then we let $\theta$ tend to $0$ and obtain $\lvert\sigma(a)\rvert\ge1$, which is false.
Therefore $J\cap Q\subset\{q=-\infty\}$, and $J\cap Q$ has measure zero.

\emph{The curve.}
Let $a\in Q\setminus(J\cup E)$, and suppose that $u(a)>M$.
Since $a\notin J$, there is a holomorphic function $f$ on $V$ with $\lvert f(a)\rvert>\max_K\lvert f\rvert$.
The analytic set $Y=\{f=f(a)\}$ does not meet $K$.
It has dimension one at each of its points, because $f$ is not constant.
Define $\chi=\max(u-M,0)$ on $Y\cap Q$ and $\chi=0$ on $Y\setminus Q$.
This makes sense, because $Y\cap Q\cap E=\varnothing$.
The function $\chi$ vanishes near $Y\cap\partial Q$.
Indeed, $u\le M$ on the part of $Q\setminus E$ near $\{\lvert\tau\rvert=1\}$ and near $\{\lvert\sigma\rvert=\varepsilon/2\}$, and $Y\cap B=\varnothing$.
Hence $\chi$ is upper semicontinuous on $Y$, and it is locally the restriction of a plurisubharmonic function.

Choose $\kappa>0$ with $\kappa(\lvert\tau\rvert^2+\lvert\sigma\rvert^2)<\chi(a)$ on $V$.
The function $\chi+\kappa(\lvert\tau\rvert^2+\lvert\sigma\rvert^2)$ attains its maximum over the compact set $Y\cap\overline Q$ at a point $x$.
Its value at $a$ is at least $\chi(a)$, so $\chi(x)>0$ and $x\in Q$.
By the local parametrization of analytic curves \cite[Chapter~II, Example~4.27]{Dem}, there is a nonconstant holomorphic map $\gamma\colon\Delta\to Y\cap Q$ with $\gamma(0)=x$.
The subharmonic function $\chi\circ\gamma+\kappa\lvert\gamma\rvert^2$ attains its maximum at $0$, so it is constant.
Then $\kappa\lvert\gamma\rvert^2$ has Laplacian at most zero, and $\gamma$ is constant, a contradiction.
Thus $u\le M$ on $Q\setminus(J\cup E)$, which has full measure in $Q$.
\end{proof}

\begin{proof}[Proof of \cref{prop:local-boundedness}]
The set $U$ is open and contains $D\setminus E$, because $u$ is upper semicontinuous.
Since $D\setminus E$ is connected by \cref{fact:removable}~\ref{it:removable-connected} and dense in $D$, the set $U$ is connected.
Suppose that $U$ is not pseudoconvex.
As in the proof of \cite[Chapter~I, Theorem~7.2]{Dem}, we construct a family of discs that leaves $U$ although the boundaries of the discs stay in a compact subset of $U$, and we show that $u$ is bounded above near all of these discs.

\emph{The family of discs.}
For an open set $O\subset\C^k$, let $\delta_O$ be the distance to $\C^k\setminus O$.
The function $-\log\delta_U$ is not plurisubharmonic \cite[Chapter~I, Theorem~7.2]{Dem}.
Since it is continuous, there are $x_0\in U$ and $\xi\in\C^k\setminus\{0\}$ such that $x_0+\overline\Delta\xi\subset U$ and the value of $-\log\delta_U$ at $x_0$ is larger than its mean over the circle $x_0+\partial\Delta\,\xi$.
We approximate its restriction to this circle uniformly from above by real trigonometric polynomials.
This gives a holomorphic polynomial $g$ in one variable with
\begin{equation}\label{eq:disc}
\delta_U(x_0+\tau\xi)>\lvert e^{-g(\tau)}\rvert\quad(\lvert\tau\rvert=1),\qquad
\delta_U(x_0)<\lvert e^{-g(0)}\rvert .
\end{equation}
Let $x_1\in\C^k\setminus U$ be a point with $\lvert x_1-x_0\rvert=\delta_U(x_0)$, and let $\eta$ be the unit vector with $x_1-x_0=\delta_U(x_0)\eta$.
The points $x_0$, $x_1$ and the vector $\eta$ do not depend on $\xi$.
The inclusion $x_0+\overline\Delta\xi\subset U$ and \eqref{eq:disc}, with the same $g$, remain true after a small perturbation of $\xi$.
Hence we may assume that $\xi$ and $\eta$ are linearly independent.
Let $L\colon\C^{k-2}\to\C^k$ be an injective linear map whose image is a complement of the span of $\xi$ and $\eta$.
Then
\[
\Phi(\tau,\sigma,y)=x_0+\tau\xi+\sigma e^{-g(\tau)}\eta+Ly
\]
is a biholomorphic map of $\C\times\C\times\C^{k-2}$ onto $\C^k$.
By \eqref{eq:disc}, the map $\Phi$ sends the sets
\begin{equation}\label{eq:sides}
\{\lvert\tau\rvert=1,\ \lvert\sigma\rvert\le1,\ y=0\}\qquad\text{and}\qquad\{\lvert\tau\rvert\le1,\ \sigma=0,\ y=0\}
\end{equation}
into $U$, and $x_1=\Phi(0,\sigma_1,0)$ for a number $\sigma_1$ with $0<\lvert\sigma_1\rvert<1$.

The set $\Phi(\{\lvert\tau\rvert\le1,\lvert\sigma\rvert\le1,y=0\})$ lies in $D$.
To see this, let $I$ be the set of all $\sigma\in\overline\Delta$ such that the closed disc $\Phi(\overline\Delta\times\{(\sigma,0)\})$ lies in $D$.
It contains $0$ and is open in $\overline\Delta$.
The function $-\log\delta_D$ is plurisubharmonic, so on each of these discs it is bounded by its maximum over the compact set $\Phi(\{\lvert\tau\rvert=1,\lvert\sigma\rvert\le1,y=0\})$.
Hence $I$ is closed, and $I=\overline\Delta$.

\emph{The bound.}
By compactness, there are $\varepsilon\in(0,1)$ and $R>1$ such that $\Phi$ sends the set $\{\lvert\tau\rvert<R,\lvert\sigma\rvert<R,\lvert y\rvert<\varepsilon\}$ into $D$, and sends
\[
\{1-\varepsilon\le\lvert\tau\rvert\le1,\ \lvert\sigma\rvert\le1,\ \lvert y\rvert\le\varepsilon\}\qquad\text{and}\qquad\{\lvert\tau\rvert\le1,\ \lvert\sigma\rvert\le\varepsilon,\ \lvert y\rvert\le\varepsilon\}
\]
into $U$.
Let $T$ be the union of these two compact sets.
Since $\Phi(T)$ is a compact subset of $U$, there is $M\in\R$ such that $u\circ\Phi\le M$ on $T\setminus\Phi^{-1}(E)$.
Let $q\not\equiv-\infty$ be a plurisubharmonic function on $D$ with $E\subset\{q=-\infty\}$.
By Fubini's theorem, $q\circ\Phi(\cdot,\cdot,y)\not\equiv-\infty$ on the domain $V$ of \cref{lem:two-variables} for almost every $y$ with $\lvert y\rvert<\varepsilon$.
For these $y$, we apply \cref{lem:two-variables} to the function $u\circ\Phi(\cdot,\cdot,y)$ and the set of all $(\tau,\sigma)\in V$ with $\Phi(\tau,\sigma,y)\in E$.
Together with the choice of $M$, this gives $u\circ\Phi(\cdot,\cdot,y)\le M$ almost everywhere on $\Delta\times\Delta$.
By Fubini's theorem, $u\circ\Phi\le M$ almost everywhere on $\Pi=\{\lvert\tau\rvert<1,\lvert\sigma\rvert<1,\lvert y\rvert<\varepsilon\}$.
The submean inequality then gives $u\circ\Phi\le M$ on $\Pi\setminus\Phi^{-1}(E)$.
Since $\Phi(\Pi)$ is an open subset of $D$ that contains $x_1$, we get $x_1\in U$, a contradiction.
For $k=2$, there is no variable $y$, and Fubini's theorem is not needed.
\end{proof}
\section{Laurent functionals on the slices}\label{sec:functionals}

We attach to every parameter $z$ a weighted space of holomorphic functions on a slice, and we show that the norms of the functionals that give the negative Laurent coefficients vary plurisubharmonically with $z$.

\subsection{The domain and the weight}\label{subsec:setting}

In this section and in \cref{sec:proof}, $E$, $r$ and $u$ are as in \cref{thm:main}, but we do not yet use a set $A$ of parameters.
Put $v=\max(u,0)$.
Let $U$ be the set of all points of $\Omega$ that have a neighborhood $W\subset\Omega$ with $\sup_{W\setminus E}v<\infty$.
By \cref{prop:local-boundedness}, $U$ is a pseudoconvex domain with
\[
\Delta^m\times\{r\le\lvert w\rvert<1\}\subset\Omega\setminus E\subset U .
\]
By \cref{fact:removable}~\ref{it:removable-psh}, $v$ extends to a plurisubharmonic function $p$ on $U$.
Since $U\setminus E$ is dense in $U$ and $p$ is upper semicontinuous, we have $p\ge0$.

The set $S=\Omega\setminus U$ is a relatively closed subset of $E$.
If $S=\varnothing$, then $u\le v$ is locally bounded above near every point of $E$, and \cref{fact:removable}~\ref{it:removable-psh} gives the extension of $u$.
To prove \cref{thm:main}, it therefore suffices to show that $S$ is empty.

\subsection{The norms of the functionals}\label{subsec:norms}

From now on, we fix a number $s$ with $r<s<1$ (\cref{fig:setting}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\draw (0,0) rectangle (6.4,4);
\fill[gray!18] (0,3.1) rectangle (6.4,4);
\fill[gray!18] (0,0) rectangle (6.4,0.9);
\draw[dashed] (0,3.1)--(6.4,3.1);
\draw[dashed] (0,0.9)--(6.4,0.9);
\draw[densely dotted] (0,3.5)--(6.4,3.5);
\draw[densely dotted] (0,0.5)--(6.4,0.5);
\draw[line width=1.1pt] plot[smooth] coordinates {(0,1.5) (1.2,2.1) (2.6,1.7) (4.2,2.5) (5.4,2.2) (6.4,2.6)};
\draw[line width=1.1pt] plot[smooth] coordinates {(3.4,1.2) (4.4,1.45) (5.3,1.25)};
\draw (1.9,0)--(1.9,4);
\draw (0,0) rectangle (6.4,4);
\node[below] at (1.9,0) {$z$};
\node[below] at (5.9,0) {$\Delta^m$};
\node[right] at (6.4,3.1) {$\lvert w\rvert=r$};
\node[right] at (6.4,3.55) {$\lvert w\rvert=s$};
\node at (5.0,2.72) {$E$};
\node[left] at (0,2) {$w\in\Delta$};
\end{tikzpicture}
\caption{The set $E$ in $\Omega=\Delta^m\times\Delta$ and the slice over $z$ (schematic).
The disc $\Delta$ is drawn as a vertical segment, so that the circles $\lvert w\rvert=r$ and $\lvert w\rvert=s$ appear as pairs of lines.
The shaded region $\{r<\lvert w\rvert<1\}$ does not meet $E$, and the Laurent coefficients are computed on circles $\lvert w\rvert=s$ in this region.}
\label{fig:setting}
\end{figure}

\begin{definition}\label{def:functional}
For $z\in\Delta^m$, let $\cH_z$ be the Hilbert space of all holomorphic functions $f$ on the open set $U_z\subset\Delta$ with
\[
\lVert f\rVert_z^2=\int_{U_z}\lvert f(w)\rvert^2e^{-p(z,w)}\,dA(w)<\infty .
\]
For $j\ge1$, put
\[
\ell_j(f)=\frac1{2\pi i}\int_{\lvert w\rvert=s}f(w)w^{j-1}\,dw
\qquad\text{and}\qquad
b_j(z)=\sup\{\lvert\ell_j(f)\rvert^2:f\in\cH_z,\ \lVert f\rVert_z\le1\}.
\]
\end{definition}

The number $\ell_j(f)$ is the coefficient of $w^{-j}$ in the Laurent expansion of $f$ on $\{r<\lvert w\rvert<1\}$.
The number $b_j(z)$ is the square of the norm of $\ell_j$ on $\cH_z$, and
\begin{equation}\label{eq:functional-bound}
\lvert\ell_j(f)\rvert^2\le b_j(z)\lVert f\rVert_z^2\qquad(f\in\cH_z).
\end{equation}

\begin{lemma}\label{lem:usc}
Let $j\ge1$.
The function $b_j$ of \cref{def:functional} is finite and upper semicontinuous on $\Delta^m$.
\end{lemma}

\begin{proof}
Let $z_\nu\to z$ in $\Delta^m$ be a sequence for which $b_j(z_\nu)$ has a limit in $[0,\infty]$.
We show that this limit is finite and at most $b_j(z)$.
The constant sequence $z_\nu=z$ then gives the finiteness of $b_j(z)$.

Choose $f_\nu\in\cH_{z_\nu}$ with $\lVert f_\nu\rVert_{z_\nu}\le1$ and $\lvert\ell_j(f_\nu)\rvert^2\ge\min(b_j(z_\nu),\nu)-1/\nu$.
Let $K\subset U_z$ be compact.
Since $U$ is open, there are a compact neighborhood $K'\subset\Delta$ of $K$ and a neighborhood $W$ of $z$ with compact closure such that $\overline W\times K'\subset U$.
The function $p$ is bounded above on $\overline W\times K'$.
Hence the integrals $\int_{K'}\lvert f_\nu\rvert^2\,dA$ are bounded for large $\nu$, and the functions $f_\nu$ are uniformly bounded on $K$.
By Montel's theorem and a diagonal argument, we may assume that $f_\nu$ converges locally uniformly on $U_z$ to a holomorphic function $f$.

The upper semicontinuity of $p$ gives $\liminf_\nu e^{-p(z_\nu,w)}\ge e^{-p(z,w)}$.
By Fatou's lemma, for every compact set $K\subset U_z$,
\[
\int_K\lvert f\rvert^2e^{-p(z,\cdot)}\,dA\le\liminf_{\nu\to\infty}\int_K\lvert f_\nu\rvert^2e^{-p(z_\nu,\cdot)}\,dA\le1 .
\]
Thus $\lVert f\rVert_z\le1$.
The circle $\lvert w\rvert=s$ is a compact subset of $U_z$, so $\ell_j(f_\nu)\to\ell_j(f)$.
It follows that $b_j(z_\nu)$ converges to $\lvert\ell_j(f)\rvert^2\le b_j(z)$.
\end{proof}

\Cref{lem:psh} is a case of a theorem of Berndtsson \cite[Theorem~2.3]{Be18} on families of measures on the slices of a pseudoconvex domain.
The detailed proof in \cite{Be06} is written for point evaluations, and we derive the lemma from \cref{fact:blocki}.

\begin{lemma}\label{lem:psh}
Let $j\ge1$, and let $b_j$ be the function of \cref{def:functional}.
Then $\log b_j$ is plurisubharmonic on $\Delta^m$ or identically $-\infty$.
\end{lemma}

\begin{proof}
We extend an almost extremal function from $U_z$ to the neighboring slices with the optimal $L^2$ bound, and we compare its coefficient with $b_j$ on these slices.

The function $\log b_j$ is upper semicontinuous by \cref{lem:usc}.
Let $z\in\Delta^m$, $\xi\in\C^m$ and $R>0$ with $z+\overline{\Delta_R}\,\xi\subset\Delta^m$.
It suffices to prove
\begin{equation}\label{eq:submean}
\log b_j(z)\le\frac1{\pi R^2}\int_{\Delta_R}\log b_j(z+t\xi)\,dA(t).
\end{equation}
Indeed, an upper semicontinuous function that satisfies the submean inequality over small discs has the maximum principle, also after we subtract a harmonic function.
Hence its restriction to every complex line is subharmonic or identically $-\infty$.
We may assume $b_j(z)>0$.
Let $0<\varepsilon<b_j(z)$, and choose $f\in\cH_z$ with $\lVert f\rVert_z\le1$ and $\lvert\ell_j(f)\rvert^2\ge b_j(z)-\varepsilon$.

\emph{Extension of $f$.}
The set $D=\{(w,t)\in\C\times\Delta_R:(z+t\xi,w)\in U\}$ is pseudoconvex, the function $(w,t)\mapsto p(z+t\xi,w)$ is plurisubharmonic on $D$, and $U_z$ is the set of all $w$ with $(w,0)\in D$.
By \cref{fact:blocki}, there is a holomorphic function $F$ on $D$ with $F(\cdot,0)=f$ such that the function $h(t)=\lVert F(\cdot,t)\rVert_{z+t\xi}^2$ satisfies
\begin{equation}\label{eq:mean-norm}
\frac1{\pi R^2}\int_{\Delta_R}h(t)\,dA(t)\le1 .
\end{equation}
In particular, $h(t)<\infty$ for almost every $t$.

\emph{The coefficient of the extension.}
The product of the circle $\lvert w\rvert=s$ and $\Delta_R$ lies in $D$, so $\alpha(t)=\ell_j(F(\cdot,t))$ is a holomorphic function on $\Delta_R$.
By \eqref{eq:functional-bound}, for almost every $t$,
\begin{equation}\label{eq:pointwise}
\log\lvert\alpha(t)\rvert^2\le\log b_j(z+t\xi)+\log h(t).
\end{equation}
Here and below, the right side is read as $-\infty$ if one of its terms is $-\infty$.
By \cref{lem:usc}, $b_j(z+t\xi)\le C$ for $t\in\Delta_R$ with a constant $C$.
Hence $\lvert\alpha\rvert^2\le Ch$ almost everywhere, and the positive part of $\log\lvert\alpha\rvert^2$ is integrable.
The mean of the subharmonic function $\log\lvert\alpha\rvert^2$ over $\Delta_\rho$, $\rho<R$, is at least $\log\lvert\alpha(0)\rvert^2>-\infty$.
Letting $\rho\to R$, we obtain
\[
\log(b_j(z)-\varepsilon)\le\log\lvert\alpha(0)\rvert^2\le\frac1{\pi R^2}\int_{\Delta_R}\log\lvert\alpha\rvert^2\,dA .
\]
We integrate \eqref{eq:pointwise}.
Both terms on its right side are bounded above by integrable functions.
By Jensen's inequality and \eqref{eq:mean-norm}, the mean of $\log h$ is at most $0$.
Hence the right side of \eqref{eq:submean} is at least $\log(b_j(z)-\varepsilon)$.
Letting $\varepsilon\to0$, we obtain \eqref{eq:submean}.
\end{proof}
\section{Proof of the main theorem}\label{sec:proof}

We keep the notation of \cref{sec:functionals}.
We first show that the functions $b_j$ vanish on $A$ up to a pluripolar set, and hence everywhere.
Then the holomorphic functions on $U$ with finite weighted norm extend to $\Omega$, and those with a prescribed value at one point give an upper bound for $p$.

\begin{lemma}\label{lem:vanishing}
Let $b_j$ be the functions of \cref{def:functional}.
There is a pluripolar set $P\subset\Delta^m$ such that $b_j(z)=0$ for all $j\ge1$ and all $z\in\Delta^m\setminus P$ for which $u(z,\cdot)$ is locally bounded above near every point of $E_z$.
\end{lemma}

\begin{proof}
Let $q\not\equiv-\infty$ be a plurisubharmonic function on $\Omega$ with $E\subset\{q=-\infty\}$.
Choose $w_0\in\Delta$ with $q(\cdot,w_0)\not\equiv-\infty$, and put $P=\{z\in\Delta^m:q(z,w_0)=-\infty\}$.
For $z\notin P$, the function $q(z,\cdot)$ is subharmonic and not identically $-\infty$, so $E_z$ is polar.

Let $z\notin P$ be a point as in the lemma, and let $f\in\cH_z$.
We show that $f$ extends to a holomorphic function on $\Delta$.
The set $S_z=\Delta\setminus U_z$ is relatively closed and contained in the polar set $E_z$.
Every point of $S_z$ is the center of an open disc $O\subset\Delta$ such that $u(z,\cdot)\le M$ on $O\setminus E_z$ for a constant $M\ge0$.
Then $p(z,\cdot)=v(z,\cdot)\le M$ on $O\setminus E_z$.
Since $E_z$ has measure zero, the submean inequality gives $p(z,\cdot)\le M$ on $O\cap U_z$.
Hence
\[
\int_{O\setminus S_z}\lvert f\rvert^2\,dA\le e^M\lVert f\rVert_z^2<\infty,
\]
and $f$ extends to a holomorphic function on $O$ by \cref{fact:polar-l2}.
The extensions agree on overlaps, because $S_z$ has empty interior.
Thus $f$ extends to $\Delta$, and $\ell_j(f)=0$ by Cauchy's theorem.
\end{proof}

\begin{lemma}\label{lem:extension}
Suppose that the functions $b_j$ of \cref{def:functional} vanish identically for all $j\ge1$.
Let $F$ be a holomorphic function on $U$ with $\int_U\lvert F\rvert^2e^{-p}\,dV<\infty$.
Then $F$ extends to a holomorphic function on $\Omega$, and
\begin{equation}\label{eq:maximum}
\lvert F(z,w)\rvert\le\max_{\lvert w'\rvert=s}\lvert F(z,w')\rvert\qquad((z,w)\in U,\ \lvert w\rvert\le s).
\end{equation}
\end{lemma}

\begin{proof}
On $\Delta^m\times\{r<\lvert w\rvert<1\}$, we have the Laurent expansion $F(z,w)=\sum_{l\in\Z}c_l(z)w^l$ with holomorphic coefficients $c_l$ on $\Delta^m$.
By Fubini's theorem, $F(z,\cdot)\in\cH_z$ for almost every $z$.
For these $z$, \eqref{eq:functional-bound} gives $c_{-j}(z)=\ell_j(F(z,\cdot))=0$ for all $j\ge1$.
Hence $c_{-j}$ vanishes almost everywhere, and by continuity it vanishes identically.
The series $\sum_{l\ge0}c_l(z)w^l$ converges locally uniformly on $\Omega$ by Cauchy's estimates on circles $\lvert w\rvert=\rho$ with $\rho$ close to $1$.
Its sum is equal to $F$ on $\Delta^m\times\{r<\lvert w\rvert<1\}$, and hence on the domain $U$.
The maximum principle on the discs $\{z\}\times\Delta_s$ gives \eqref{eq:maximum}.
\end{proof}

\begin{lemma}\label{lem:bound}
Suppose that the functions $b_j$ of \cref{def:functional} vanish identically for all $j\ge1$.
Then $U=\Omega$.
\end{lemma}

\begin{proof}
To bound $p$ at a point $a$, we take a holomorphic function with the value $1$ at $a$ and compare it with its values near the circle $\lvert w\rvert=s$.

Let $Z\subset\Delta^m$ be compact.
We show that $p$ is bounded above on $U\cap(Z\times\Delta_s)$.
Choose $\rho>0$ so small that $r<s-\rho$ and $s+\rho<1$, and that the closed polydisc of radius $\rho$ about every point of $Z$ lies in $\Delta^m$.
The union of the closed polydiscs of radius $\rho$ about the points $(z,w)$ with $z\in Z$ and $\lvert w\rvert=s$ is a compact subset of $U$.
Let $M$ be the maximum of $p$ on this set.

Let $a=(z,w)\in U$ with $z\in Z$ and $\lvert w\rvert<s$.
By \cref{cor:point}, applied to $U\subset\Delta^{m+1}$ and the weight $p$, there is a holomorphic function $F$ on $U$ with $F(a)=1$ and $\int_U\lvert F\rvert^2e^{-p}\,dV\le(4\pi)^{m+1}e^{-p(a)}$.
By \eqref{eq:maximum}, there is $w'$ with $\lvert w'\rvert=s$ and $\lvert F(z,w')\rvert\ge1$.
Let $\Pi$ be the polydisc of radius $\rho$ about $(z,w')$.
The submean inequality for $\lvert F\rvert^2$ gives
\[
1\le\frac1{(\pi\rho^2)^{m+1}}\int_\Pi\lvert F\rvert^2\,dV
\le\frac{e^M}{(\pi\rho^2)^{m+1}}\int_U\lvert F\rvert^2e^{-p}\,dV
\le\Bigl(\frac4{\rho^2}\Bigr)^{m+1}e^{M-p(a)} .
\]
Hence $p(a)\le M+(m+1)\log(4/\rho^2)$, and the right side does not depend on $a$.

Let $x\in E$.
Then $x\in Z\times\Delta_s$ for a compact set $Z\subset\Delta^m$ that contains a neighborhood of the first component of $x$.
By the bound for $p$, the function $v$ is bounded above on $W\setminus E$ for a neighborhood $W$ of $x$, so $x\in U$.
Therefore $E\subset U$, and $U=\Omega$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Let $P$ be the set of \cref{lem:vanishing}, and let $j\ge1$.
The function $b_j$ vanishes on $A\setminus P$.
This set is not pluripolar, because $A$ is not pluripolar and the union of two pluripolar subsets of $\Delta^m$ is pluripolar.
By \cref{lem:psh}, $\log b_j$ is identically $-\infty$, so $b_j\equiv0$.
Now \cref{lem:bound} gives $U=\Omega$, that is, $S=\varnothing$.
As shown in \cref{subsec:setting}, this proves the theorem.
\end{proof}
\section{The set of parameters}\label{sec:sharpness}

We prove \cref{cor:dichotomy}, which describes the sets of parameters over which $u$ can be bounded above near $E$, and we comment on the hypotheses of \cref{thm:main}.

\begin{proof}[Proof of \cref{cor:dichotomy}]
Let $A_u$ be the set in the corollary.
If $u$ extends to a plurisubharmonic function on $\Omega$, then $u$ is locally bounded above near every point of $E$, because the extension is upper semicontinuous.
Hence $A_u=\Delta^m$.
Conversely, if $A_u$ is not pluripolar, then $u$ extends by \cref{thm:main}, and hence $A_u=\Delta^m$.
Since $\Delta^m$ is not pluripolar, this proves both assertions.
\end{proof}

The hypothesis $E\subset\Delta^m\times\Delta_r$ of \cref{thm:main} cannot be omitted, by another example in \cite[p.~780]{EA92}.
Let $z_1$ be the first coordinate of $z$, and let $E$ be the hyperplane $\{z_1=0\}$.
The slices of $E$ over the parameters with $z_1\ne0$ are empty, but $1/\lvert z_1\rvert$ does not extend across $E$.

A set $A$ that is not pluripolar can have measure zero.
An example is the cube $(-\frac12,\frac12)^m\subset\R^m\cap\Delta^m$.
A real interval is not polar in $\C$.
Hence a plurisubharmonic function on $\Delta^m$ that is $-\infty$ on the cube is $-\infty$ on $\Delta^m$, by an application of this fact in each variable.

\end{document}